\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,url}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\author{Xiao Yichen\\[3pt]\small Independent Researcher\\\small ORCID 0009-0004-8474-7298}
\date{}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\title{Maximal inertia in a disk and inscribed triangles at fixed isotropic radius}
\begin{document}
\maketitle
\begin{abstract}
Consider planar convex bodies of prescribed area in the unit disk with vanishing first and second complex moments. For every area from that of the inscribed equilateral triangle to that of the disk, including both endpoints, three equal cuts spaced at equal angles maximize the polar moment uniquely up to rotation. We apply this result to the area fraction of a largest inscribed triangle at fixed outer radius measured from the centroid in isotropic position. We obtain stability estimates in area and Hausdorff distance. Near the disk, the Hausdorff estimate has two scales. Two prescribed moments of the radius deficit give sharp bounds on the mean of the optimal loss curve. For the actual geometric loss, the lower estimate applies.\par\smallskip\noindent\textit{Keywords.} polar moment, isotropic position, convex body, sharp stability, inscribed triangle.
\end{abstract}
\section{A constrained moment problem}
Let $D$ be the closed unit disk in $\mathbb R^2$. We also write points as complex numbers $z$. By a convex body we mean a compact convex set with interior. We consider bodies $K\subset D$ with
\begin{equation}\label{mom}
                  \int_K z\,dA=\int_K z^2\,dA=0 .
\end{equation}
Equivalently their uniform probability measures have centroid zero and scalar covariance matrix. Put
\[
  V=|K|,\qquad J(K)=\int_K |x|^2\,dA(x),\qquad L=J(K)/V,
  \qquad V_c=3\sqrt3/4.
\]
Fix three unit vectors $n_i$ at mutual angles $2\pi/3$. For $1/2\le h\le1$ set
\[
 T_h=D\cap\bigcap_{i=1}^3\{x:n_i\cdot x\le h\},\quad
 b(h)=\arccos h-h\sqrt{1-h^2},\quad V(h)=\pi-3b(h).
\]
The caps have disjoint interiors, so $|T_h|=V(h)$. Rotation gives \eqref{mom}. Write $J_*(V(h))=J(T_h)$. Integrating on a moving chord, or differentiating and using the value for the disk, gives
\begin{align}
 J_*(V(h))&=V(h)/2-h(1-h^2)^{3/2},\label{refJ}\\
 V'(h)&=6\sqrt{1-h^2},\qquad
 \lambda(V(h))=J_*'(V(h))=\frac{1+2h^2}{3}.\label{refD}
\end{align}
The inverse $h=h(V)$ runs from $1/2$ to $1$ as $V$ increases from $V_c$ to $\pi$.

\begin{theorem}\label{main}
If $K\subset D$ satisfies \eqref{mom} and $V_c\le V\le\pi$, then
\[
                       J(K)\le J_*(V).
\]
Equality holds precisely for rotations of $T_{h(V)}$.
\end{theorem}

The two moment conditions will play distinct roles. They first allow a comparison of parallel sections as soon as one support line is sufficiently close to zero. In the remaining case they force the quadratic part of a multiplier to be positive definite. To obtain this sign we compare the objective with the entire curve \eqref{refJ}, varying the area as well. We return to fixed area only for a finite-dimensional variation at the end.
\section{Perturbing a convex arc and the lower endpoint}
We record two elementary arguments so that endpoint rigidity and the treatment of potentially singular arcs do not require a regularity hypothesis.

\begin{lemma}\label{perturb}
Write a piece of the upper boundary of a convex body as $y=u(x)$ on an open interval inside its projection. If $\nu=-u''$ has at least nine distinct support points in that interval, there is a nonzero continuous function $f$ supported on a compact subinterval for which $u+t f$ is an admissible concave boundary for all sufficiently small positive and negative $t$, and
\[
                  \int f(x)(1,x,u,x^2,xu,u^2)\,dx=0.
\]
Area, both first moments and all three second moments have zero first variation. The area stays fixed exactly.
\end{lemma}
\begin{proof}
The second derivative is taken in distributions. The decreasing one-sided slopes of $u$ give the locally finite positive measure $\nu$. Choose nine pairwise disjoint small compact subintervals of positive mass, all inside the given interval. Take a linear combination $\zeta$ of the nine restrictions of $\nu$ and put
\[
                    f(x)=\int(x-y)_+\,d\zeta(y).
\]
Impose $\int d\zeta=\int y\,d\zeta=0$ and the six displayed conditions. These are eight homogeneous linear equations on nine coefficients, so we can take $\zeta\ne0$. Then $f''=\zeta$, and $f$ vanishes outside the span of those subintervals. Since $|\zeta|\le C\nu$, both signs of a sufficiently small variation preserve concavity, with no change near the ends. On this compact span the lower boundary is strictly below the upper one. The first derivatives follow by taking vertical slices. The area increment is exactly $t\int f$.
\end{proof}

We use the following planar affine inequality
\begin{equation}\label{affine}
                  \det\operatorname{Cov}(K)\le |K|^2/108,
\end{equation}
with equality only for triangles. Here covariance uses the centroid and uniform probability in arbitrary affine coordinates. We give details. The ratio is unchanged under nonsingular affine maps. For a polygon with at least four vertices, take three successive vertices $a,v,b$ and slide $v$ parallel to $ab$. This preserves area on the maximal interval of convexity, and at either end a vertex disappears by collinearity. Indeed, convexity at $a$ and $b$ imposes two finite end constraints, since the vertices adjacent to the ear on the fixed part lie strictly on the other side of $ab$.

In orthonormal coordinates with $ab$ horizontal, uniform points move from $(X,Y)$ to $(X+tW,Y)$ where $W$ is the barycentric coordinate of $v$ on the triangular ear and zero elsewhere. The determinant is quadratic in $t$, with strictly positive quadratic coefficient
\[
 \operatorname{Var}(W)\operatorname{Var}(Y)-\operatorname{Cov}(W,Y)^2.
\]
Indeed $W$ cannot be affine in $Y$ on both the fixed part of positive area and the ear. Passing to an endpoint increases the determinant. Iteration reduces to a triangle, for which direct integration gives \eqref{affine} with equality. Polygonal approximation gives the inequality in general by convergence of moments.

For rigidity, suppose a nonpolygon attained equality. Put it in centered coordinates with covariance $\sigma^2 I$. There is an accumulation point of extreme points. With its direction as positive vertical axis, the upper boundary near it is concave, positive and has infinitely many points of curvature support. Indeed the origin is interior, so the projection contains a neighborhood of zero and the lower and upper boundaries there are separated. A neighborhood on which the curvature measure vanishes is affine and contains no extreme point in its relative interior. Apply Lemma~\ref{perturb} on this positive arc, without a disk constraint. The centroid is $O(t^2)$. The covariance is $\sigma^2 I+t^2 R+o(t^2)$ with
\[
                     \operatorname{tr} R=V^{-1}\int u f^2\,dx>0
\]
by vertical integration. Subtracting the centroid affects only order four. The determinant thus increases to second order, a contradiction.

Under \eqref{mom} the covariance is $(L/2)I$, so $L\le V/(3\sqrt3)$. This proves Theorem~\ref{main} at $V_c$, since $J_*(V_c)/V_c=1/4$. A centered triangle with scalar covariance is equilateral by applying an affine map to an equilateral one. Its area fixes its scale. At $V=\pi$ the only body is $D$.
\section{Comparison along a support}
Suppose $V_c<V<\pi$. If $K$ has a support distance at most $h=h(V)$, rotate so that this is the right endpoint of its projection on the horizontal axis. Put one of the three normals of $T_h$ along this axis. The vertical section lengths of the two bodies are $f$ and
\[
 f_*(x)=2\min\{\sqrt{1-x^2},(2h+x)/\sqrt3\}\quad (-1\le x\le h),
\]
extended by zero. Since $K\subset D$ and $f$ is concave on its projection, up to endpoints the set $f>f_*$ is an interval. Indeed on the projection this is equivalent to exceeding the affine term in the minimum. Unless the lengths coincide almost everywhere the interval is nonempty by equality of area. Calling the endpoints $a,b$, the common area and first moment give
\[
 \int x^2(f-f_*)\,dx
   =\int (x-a)(x-b)(f-f_*)\,dx<0.
\]
Twice the left side is the difference of polar moments.

When the lengths agree, the vertical second moments must agree as well. If the section midpoints have height $y(x)$, the vertical second moment is $\int(f^3/12+fy^2)\,dx$. For $T_h$ the midpoints have zero height. Thus $f y^2=0$ almost everywhere and the two closed convex bodies with interior coincide.

We can now argue by contradiction. Maximize
\[
                         \Psi(K)=J(K)-J_*(|K|)
\]
over the bodies in Theorem~\ref{main}. Compactness in Hausdorff distance and continuity of area and moments give a maximum. The area restriction excludes lower-dimensional limits. If the inequality or its equality statement fails, there is a maximizing body different from any rotated model, with $\Psi\ge0$ and $V_c<V<\pi$. The argument above and compactness of the directions imply
\begin{equation}\label{strict}
            hD\subset\operatorname{int}K.
\end{equation}
In the rest of the proof $K$ denotes this putative maximizer.
\section{A finite-dimensional correction on a convex set}
Write $\rho$ for the radial function of $K$. Its reciprocal $s$ is the support function of the polar body. Conversely any support function $s\ge1$ on the unit circle represents in this way a convex body with zero in its interior contained in $D$. This follows from the polar half-space inequalities and the bipolar theorem. The admissible functions form a convex set $\Sigma$ by Minkowski addition. On a uniform neighborhood of $s$ define $F$ with five components, the integrals of
\[
                 x_1,\quad x_2,\quad x_1^2-x_2^2,\quad 2x_1x_2
\]
and the value $\Psi$. Use polar integration also for continuous positive functions outside $\Sigma$. Each homogeneous integrand $H$ of degree $j$ gives the functional $\int H(n)s(n)^{-j-2}\,d\theta/(j+2)$ for $n=(\cos\theta,\sin\theta)$. Thus $F$ is continuously differentiable in the uniform norm.

Let $\Gamma\subset\mathbb R^5$ be the convex cone generated by $v(q)=DF(s)(q-s)$, $q\in\Sigma$, together with $v_0=-e_5$. We claim that for any $s_t\in\Sigma$ tending uniformly to $s$ with
\[
 F(s_t)=F(s)+\epsilon_t a+o(\epsilon_t),\quad 0<\epsilon_t\longrightarrow0,
\]
one has $-a\notin\operatorname{int}\Gamma$.

Indeed, otherwise $-a$ is a positive combination $\sum_{i=0}^m\alpha_i v_i$ of finitely many generators including $v_0$ and spanning $\mathbb R^5$. To see this, first subtract a small positive multiple of the sum of a basis of generators and $v_0$, then represent the remainder. Write $v_i=v(q_i)$ for $i>0$. For $\beta$ near $\alpha$ put
\[
 z_t(\beta)=s_t+\epsilon_t\sum_{i=1}^m\beta_i(q_i-s_t),
 \qquad H_t(\beta)=\frac{F(z_t(\beta))-F(s)}{\epsilon_t}-\beta_0 e_5.
\]
This is a convex combination in the first formula for small $t$. Uniformly on a closed neighborhood we have $H_t(\beta)=a+\sum_i\beta_i v_i+o(1)$. Choose a right inverse $R$ for the linear map $\beta\mapsto\sum_i\beta_i v_i$. On a small fixed closed ball centered at zero the continuous map $y\mapsto y-H_t(\alpha+Ry)$ takes the ball to itself. A fixed point gives $H_t=0$ with all $\beta_i>0$. This fixes the four constraints and improves $\Psi$ by $\epsilon_t\beta_0$, contrary to maximality. Area remains in the open range.

With $s_t=s$ this gives a nonzero functional $w$ nonpositive on $\Gamma$ by separation. We will also use its converse implication
\begin{equation}\label{correction}
 \text{some nonzero } w \text{ nonpositive on }\Gamma
                     \text{ satisfies } w\cdot a\le0 .
\end{equation}
Indeed this follows by separating $-a$ from the interior, using that $\Gamma$ is a cone. If the cone has empty interior, take either sign of a nonzero annihilator of its span.
\section{All multipliers are positive definite}
To each such nonzero $w$ corresponds a polynomial
\[
 P(x)=\eta(|x|^2-\lambda)+\ell\cdot x+x^\top Qx,
 \qquad Q=Q^\top,\quad\operatorname{tr}Q=0,\quad\eta=w_5\ge0.
\]
Here $\lambda$ is evaluated at $V$. Nonpositivity on all $v(q)$ reads
\begin{equation}\label{first}
        -\int \rho^3 P(\rho n)(q-s)\,d\theta\le0\qquad(q\in\Sigma).
\end{equation}
For a variation within $\Sigma$ with $\|s_t-s\|_\infty=O(t)$ the upper right derivative of $\int_{K_t}P$ is therefore nonpositive. This uses the derivative of $J_*$ in the area term. In particular it applies to small affine motions within the disk. Such motions move the body by $O(t)$ in Hausdorff distance, hence change reciprocal radii by $O(t)$ by the common inner disk and the two inclusions in dilates by $1+O(t)$.

For $R\succeq0$ symmetric take $(I-tR)K$. Changing variables gives the derivative
\[
     -V\operatorname{tr}\bigl(R[\eta(2L-\lambda)I+LQ]\bigr).
\]
For $(1-t)K+tz$ with any $z\in D$ it gives $V[\ell\cdot z-2\eta(2L-\lambda)]$. Consequently
\[
             \eta(2L-\lambda)I+LQ\succeq0,\qquad
             |\ell|\le 2\eta(2L-\lambda).
\]
If $\eta=0$, the first inequality gives $Q=0$ by its zero trace, and the second gives $\ell=0$. Normalize henceforth to $\eta=1$. Since $2L=\int\rho^4/\int\rho^2<1$ and $\lambda\ge1/2$, we have
\begin{equation}\label{positive}
  \|Q\|\le2-\lambda/L<1,\qquad
  P(x)=x^\top Ax+\ell\cdot x-\lambda,\quad A=I+Q\succ0 .
\end{equation}
The normalized multipliers form a nonempty compact set.

For every extreme point $p$ of $K$ we have $P(p)\ge0$. Otherwise choose a sufficiently small open ball about $p$ in which $P<0$. Separate $p$ strictly from the compact convex hull of the part of $K$ outside this ball, which excludes $p$ by extremality. The resulting truncation retains a disk about zero, increases the reciprocal radius on an open set and changes it only on rays whose old endpoints are in the ball. This contradicts \eqref{first}.

Finally $C=\partial K\cap\partial D$ has positive arc length. For the clipped dilation $(1+t)K\cap D$, use the radial function $\min((1+t)\rho,1)$. The derivative inequality and dominated convergence give
\[
 0\ge\int_{\rho<1}\rho^2 P(\rho n)\,d\theta
      =2V(2L-\lambda)-\int_C P\,ds.
\]
For $W(V)=2J_*(V)-\lambda V$ both endpoint values vanish and $W''=-V\lambda''<0$ since $\lambda''=1/(27(1-h^2)^2)$. Thus $2J(K)-\lambda V\ge W(V)>0$ in the open interval, proving the assertion.
\section{Finitely many straight edges}
Call each component of the complement of $C$ on the circle a gap. Over a gap, follow the boundary of $K$ by rays from the origin. We show it is a finite chain of straight edges.

Otherwise there are infinitely many extreme points over this gap, with an accumulation point $p$ possibly on the circle. By continuity $P(p)\ge0$ for every normalized multiplier. For $e=p/|p|$ we have
\[
 \partial_e P(p)=(P(p)+\lambda+p^\top A p)/|p|>0 .
\]
Compactness gives a common neighborhood where this derivative is positive for all the multipliers. With $e$ vertical, the upper boundary in this neighborhood is a concave graph $u$. Select nine distinct extreme points inside the gap sufficiently near $p$, on the same side in the case of accumulation at a gap endpoint. Each belongs to the support of $-u''$. They can be enclosed in a compact subinterval of this graph strictly inside $D$ and within the neighborhood.

Use Lemma~\ref{perturb} there. The resulting convex bodies stay inside $D$ for either sign of small $t$ and the reciprocal radii converge uniformly. Integrating polynomials on vertical lines gives $F(s_t)=F(s)+t^2 a+o(t^2)$ with
\[
                       w\cdot a=\frac12\int f^2\partial_eP(x,u(x))\,dx>0
\]
for every normalized $w$. Area stays fixed. This contradicts \eqref{correction}. Thus each gap has finitely many extreme points in its interior and therefore consists of a finite chain between its endpoints. In fact any nonextreme point lies in the relative interior of a straight side of the boundary.

Consider any maximal edge $[a,b]$ in one such chain. The body is the intersection of $D$ with all the half-planes along these edges, as seen on each ray. Even before finiteness of the number of gaps is known, the normal of this edge is isolated among edge normals. At each endpoint there is a distinct supporting direction, from the neighboring edge in the interior or from the disk at a circle contact. These directions are on opposite sides of the chosen normal and the open angles between it and the respective directions expose just the corresponding endpoint. No other edge normal lies there.

If $R$ is the intersection with the chosen half-plane omitted, the relative interior of $[a,b]$ lies in the interior of $R$. Indeed, the disk is slack there and the remaining normals have compact closure away from the unique supporting normal, so their inequalities have uniform slack at each such point. The section of $R$ along the edge line is precisely $[a,b]$. With outer normal $n$, unit tangent $\tau$ and support distance $d$, replace the half-plane by
\[
             (n-t c_1\tau)\cdot x\le d+t c_0.
\]
The reciprocal radius is the maximum of the one for $R$ and $(n-t c_1\tau)\cdot n(\theta)/(d+t c_0)$, where $n(\theta)$ is the radial unit vector. Thus it varies by $O(|t|)$ for both signs. Taking slices perpendicular to the edge, dominated convergence gives
\[
             \int_{[a,b]}P\,ds=\int_{[a,b]}(\tau\cdot x)P\,ds=0.
\]
The two endpoint slices need no derivative. These two identities force
\begin{equation}\label{edge}
 P((1-z)a+zb)=(b-a)^\top A(b-a)(z^2-z+1/6).
\end{equation}
In particular all vertices of a chain have the same positive value of $P$, and the edges have equal length for the metric of $A$.
\section{Four gaps at most and five independent constraints}
Let $g(\theta)=P(n(\theta))$. If $g$ is constant, the first two harmonics give $\ell=0$ and $Q=0$. All vertices in a chain must then have the same radius as its endpoints. Each gap consists of a single chord and \eqref{edge} gives $(2\sqrt{1-d^2})^2/6=1-\lambda$, so $d=h$, contradicting \eqref{strict}. Otherwise $g'$ has at most four zeros counting multiplicity, by multiplying its Laurent polynomial by the square of the circle coordinate. Each gap contains a critical point by equality of the endpoint values. There are at most four gaps.

The total number $N$ of edges satisfies $N\ge4$. Indeed each edge has distance $d>h$, hence its excluded cap has area less than $b(h)$, and the caps cover the area $3b(h)$. If all gaps were single chords, these caps would have disjoint interiors. Write $F_0(b)$ for the integral of $1-|x|^2$ over a cap of area $b$. With $F_0(0)=0$ and $F_0'(b(d))=2(1-d^2)/3$, this function is strictly convex. Each cap of area $b_i<b(h)$ contributes strictly less than $b_i F_0(b(h))/b(h)$. Summing gives a strict deficit in $\pi/2-V+J(K)$ compared with the model. Thus there is a chain with an interior vertex $v$.

Parametrize each line by two independent real parameters as in the last section, equivalently the two normal velocities at the ends of its edge. These $2N$ variables give continuously differentiable integrals of continuous densities over the moving intersection. To check continuity of a partial derivative, use fixed coordinates on its original line and write the moved line as an affine height function. Integrate first in the transverse coordinate with all other constraints fixed. Except at finitely many intersections with other lines and the circle, membership in the other constraints on this graph is locally constant at each fixed horizontal coordinate. The derivative formula and its continuity follow by domination. This includes isolated circle contacts where the active endpoint constraint can switch.

The area and the four moments of \eqref{mom} have derivative of rank five. If the rank were smaller, there would be a nonzero polynomial $H$ of degree at most two with traceless quadratic part satisfying both vanishing edge integrals on every edge. At the interior vertex $v$, subtract $H(v)P/P(v)$ from $H$. On each of the two incident edges this difference has both moments zero and vanishes at an endpoint, so vanishes identically on the line. It is a scalar multiple of the product of the two line equations. This product has strict constant sign on the relative interior of a third edge. The vanishing zeroth moment forces that multiple to be zero. This is impossible since the quadratic part of $P$ has trace two.
\section{The variation of a chain}
For the second variation of $\int_K P$ make the affine change
\[
    y=A^{1/2}(x-o),\quad o=-A^{-1}\ell/2,\quad P=|y|^2-c.
\]
Write $E$ for the transformed disk and $y_0$ for the image of the old origin. Omit the common positive Jacobian factor. This change is orientation preserving. The moving-line coordinates may be chosen in this plane as well since they give a smooth change of coordinates with invertible derivative.

In each chain the edges have common half-length $b$. For an individual edge its midpoint $M$ is perpendicular to its direction by \eqref{edge}. In terms of its transformed outer normal $n$ we have $M=m n$. We check that $m>0$ even for a single chord. In the old coordinates the support distance is $d>h$ and the old half-length is at most $\sqrt{1-d^2}$. Therefore
\[
 b^2\le\|A\|(1-d^2)<2(1-h^2)<3/2,\qquad
 P(M)=-b^2/3>-1/2\ge-\lambda=P(y_0).
\]
Thus $|m|>|y_0|$. Since $n\cdot y_0<m$, the sign follows. Write $m=b\cot\delta$ with $0<\delta<\pi/2$, common to this chain by the formula for $P(M)$. Write $\kappa=2b^2/3$ for the common endpoint value of $P$. Traversing the boundary counterclockwise, any two successive edges in this chain turn through $2\delta$. Indeed the intersection projects onto either tangent at absolute distance $b$ from its midpoint, whence $m=b\cot(\gamma/2)$ for the turn $\gamma$.

We first impose this chain alone in $E$. Each line excludes an arc in the corresponding gap, since the old support distance was positive and points of $C$ satisfy every inequality. The excluded arcs cover the gap. Consecutive edges meet strictly inside $E$ and the terminal edges meet the ellipse transversally. At a terminal point only its incident line from this chain is active. Indeed if another line of the same chain met that endpoint, the entire intervening boundary from that point to its edge would be on this line by convexity of the exposed face. Thus the chain alone is exactly the specified one and the local intersection pattern of this single chain persists for small motions.

Let $u_i,v_i$ be the left and right endpoint values, in traversal order, of the affine normal speed on edge $i$. Write $w_j$ for the two outermost of these values and $\beta_j\in(0,\pi)$ for the turns between the edges and the ellipse. The second derivative of the integral over the single-chain intersection, divided by $\kappa$, is
\begin{align}
 \mathcal Q={}&\sum_i\cot\delta\,(u_i+v_i)^2
       +\sum_{i\text{ internal join}}\csc(2\delta)(v_i+u_{i+1})^2
       \nonumber\\
       &+\sum_{j=1}^2(\cot\delta-\cot\beta_j)w_j^2.\label{form}
\end{align}
\section{Endpoint terms and contacts shared by two gaps}
For clarity, move a line by giving its graph height $t f_i(s)$ over the fixed original line with tangent coordinate $s$ measured from its midpoint. In the first derivative the boundary integrand in that coordinate is $P f_i$, evaluated on the graph, between the moving endpoints. This follows from transverse slicing. The next derivative of the integrand contributes
\[
               2m\int_{-b}^{b} f_i^2\,ds
                =2\kappa\cot\delta\,(u_i^2+u_i v_i+v_i^2).
\]
At an interior join with turn $\gamma$ the velocities of the right and left integration limits in the respective tangent coordinates are
\[
  \csc\gamma\,u_{i+1}-\cot\gamma\,v_i,\qquad
  \cot\gamma\,u_{i+1}-\csc\gamma\,v_i .
\]
They follow by resolving the velocity of the intersection into components with projections $v_i,u_{i+1}$ on the two normals. After taking signs for the upper and lower limits the endpoint contribution is
\[
        \kappa[-\cot\gamma(v_i^2+u_{i+1}^2)
                             +2\csc\gamma\,v_i u_{i+1}].
\]
At the fixed ellipse the neighboring normal speed is zero, giving $-\kappa\cot\beta_j\,w_j^2$. Substituting $\gamma=2\delta$ and $\cot\delta-\cot(2\delta)=\csc(2\delta)$ proves \eqref{form}. The derivative of $P$ on the ellipse from an endpoint into the gap, per unit arc length, equals
\[
               2(m\sin\beta_j-b\cos\beta_j)
                    =2b\sin\beta_j(\cot\delta-\cot\beta_j).
\]
Its sign is that of the corresponding inward derivative of $g$ on the original circle.

Let $U_i$ now denote the part of $E$ excluded by chain $i$ under the motion. The integral on the actual intersection exceeds, or equals, the integral obtained by subtracting all the individual losses from the integral on $E$. Indeed the difference is
\[
       \int_E P\left(\sum_i {\bf 1}_{U_i}-{\bf 1}_{\cup_i U_i}\right)\,dA .
\]
At zero parameters the closed losses of different chains can meet only at shared circle contacts. This can be seen before the affine change, since the ray through an excluded point continues into the same excluded arc. Even on the closure of a cap a point at radius strictly less than one projects strictly into its excluded arc. At the possible shared endpoints $P=\kappa>0$. By compactness every overlap for sufficiently small parameters lies in their positive neighborhoods. The difference is therefore nonnegative and is zero at the original body. It suffices to use the sum of the single-chain quadratic forms, each with its positive factor $\kappa$. No twice differentiable behavior is needed of the actual intersection at a shared contact.
\section{A positive variation for every single chord}
If both inward derivatives are nonnegative and at least one is positive, \eqref{form} is positive definite on the two velocities of a single chord. We need one positive direction even when both endpoint coefficients are negative.

Return temporarily to the disk coordinates. Write $n,d$ for the normal and distance of the chord, $a=\sqrt{1-d^2}$, $q=n^\top Qn$ and $\ell_n=\ell\cdot n$. The derivative of the integral under parallel outward motion is its chord integral
\[
        2a[(1+q)d^2+\ell_n d+(1-q)a^2/3-\lambda].
\]
At the original chord the bracket is zero. Differentiate once more, holding the multiplier fixed, and eliminate $\ell_n$ with this identity. The second derivative divided by $2a$ is
\begin{equation}\label{single}
             \frac{2(d^2+h^2)+(4d^2+1)q}{3d}.
\end{equation}

Here is a uniform estimate proving positivity. Since $h\le\rho\le1$,
\[
       2L=\frac{\int\rho^4}{\int\rho^2}
         \le 1+h^2-\frac{\pi h^2}V .
\]
This follows by expanding $(1-\rho^2)(\rho^2-h^2)\ge0$. Concavity of $V(h)$ and its tangent at $1/2$ give $V(h)\le3\sqrt3(h-1/4)\le3\sqrt3 h^2$. Since $\pi>7\sqrt3/4$, we get $2L<h^2+5/12$. Now
\begin{equation}\label{chain}
 \|Q\|\le2-\frac{\lambda}{L}
  <\frac{2+8h^2}{5+12h^2}
  \le\frac{2(1+h^2)}5
  \le\frac{2(d^2+h^2)}{4d^2+1}.
\end{equation}
The last two comparisons reduce to $6h^2(4h^2-1)\ge0$ and $(1-d^2)(4h^2-1)\ge0$ after multiplying by positive factors. Thus \eqref{single} is strictly positive. Parallel motion before the affine change is also parallel motion afterwards, up to a fixed positive factor in the speed.
\section{Counting positive directions}
For each chain with at least two edges, set to zero the velocity of every end whose inward derivative of $g$ is negative. If both derivatives vanish, fix just one end. On the resulting subspace \eqref{form} is positive definite. Indeed, vanishing of all the edge and join squares forces the velocities to alternate with equal magnitude. There is either a fixed end or a strictly positive endpoint coefficient. For a single chord keep both directions when both derivatives are nonnegative and one is positive. In every other case keep the parallel direction just proved positive.

We count the dimensions lost. A multiedge chain has a point inside its circle gap with $g$ strictly greater than the endpoint value. Extend the ray from zero through an interior chain vertex to the circle. Its value at the vertex is positive and $P(0)<0$, so convexity gives strict increase. Thus for each negative inward derivative there is a local minimum strictly between that endpoint and this higher point. Two negative derivatives on one such gap give distinct minima. For a single chord with any negative derivative, equal endpoint values give at least one interior minimum, and we lose only one dimension.

In a gap where both derivatives vanish, charge its one lost dimension to an interior minimum if some value is lower than the endpoint value. Otherwise assign half a unit to each endpoint. Such a critical endpoint is either a local minimum or a stationary point without an extremum, since the nonconstant analytic function $g$ cannot be constant on a subarc. Each endpoint belongs to at most two gap closures. Interior charges are all disjoint from endpoint charges. The numbers of local minima and maxima on the circle are equal, and a stationary point without an extremum uses at least two zeros of $g'$ counted with multiplicity. The degree-two trigonometric bound therefore gives total loss at most two.

The lower second variation is positive definite on a subspace of dimension at least $2N-2\ge6$. It meets the common kernel of the five constraint derivatives in a nonzero vector $v$. By the rank calculation and the implicit function theorem there is a parameter curve $tv+o(t)$ preserving the five integrals exactly. The smooth sum of the separate chain contributions has zero first derivative in every direction by \eqref{edge}. Hence its strictly positive second-order gain survives the $o(t)$ correction. The overlap inequality gives at least this gain for the actual $\int P$. Since the five other integrals are fixed, $J$ strictly increases. This contradicts maximality and proves Theorem~\ref{main}.
\section{The sharp bound for a free triangle}
Let $K_0$ now be any planar convex body, normalized to have centroid zero and covariance $I/2$. Write
\[
 q=\max_{x\in K_0}|x|,\quad
 A_\triangle(K_0)=\frac12\max_{x,y,z\in K_0}|\det(y-x,z-x)|,\quad
 g=1-\frac{A_\triangle(K_0)}{|K_0|}.
\]
Both maxima exist by compactness. This normalization is unique up to orthogonal maps for a given body up to nonsingular affine maps.

\begin{theorem}\label{free}
The possible radii are exactly $\sqrt2\le q\le2$. There is a unique $V_q\in[V_c,\pi]$ with $J_*(V_q)/V_q=1/q^2$. For each radius
\[
                     \boxed{\qquad g\ge 1-\frac{V_c}{V_q}.\qquad}
\]
Equality holds exactly for rotations of $q T_{h(V_q)}$. No vertices are prescribed for the triangle. As $d=2-q$ tends to zero, the least loss equals
\[
                        d+\frac5{12}d^2+O(d^3).
\]
\end{theorem}

\begin{proof}
We include the support estimate $q\le2$ for completeness. Use a horizontal coordinate in a farthest direction, so the rightmost point has coordinate $q$. Let $f$ be the marginal probability density, proportional to section length. Compare with
\[
          f_0(x)=\frac{8}{9q^2}(q-x){\bf 1}_{[-q/2,q]}(x).
\]
This triangle density has mean zero and second moment $q^2/8$. On the interior of the projection $f(x)/(q-x)$ is nondecreasing by concavity and nonnegativity at the right endpoint. Extend $f$ by zero. Thus $f-f_0$ is nonnegative to the left of $-q/2$, and its negative set in $[-q/2,q]$ is an interval up to null sets. If the functions differ, mass balance gives a nonempty negative interval. Multiplication by the monic quadratic with its endpoints as roots and integration give $\int x^2 f\ge\int x^2 f_0$. Hence $1/2\ge q^2/8$.

Apply \eqref{affine} to $K=K_0/q$. Here $L=1/q^2$, so
\[
                   V\ge 3\sqrt3/q^2\ge V_c.
\]
Also $L\le1/2$ by polar integration. The reference mean $J_*(V)/V$ increases continuously from $1/4$ to $1/2$, since its derivative is $(\lambda-J_*/V)/V>0$ in the interior. Theorem~\ref{main} now gives $V\ge V_q$. Every triangle in $D$ has area at most $V_c$. Indeed we can maximize over the circle by affine dependence on one vertex at a time, then maximize twice the product of the sines of the three angles by concavity of log sine. It follows that $1-g\le V_c/V\le V_c/V_q$.

For $T_h$ the three points $-n_i$ form an inscribed equilateral triangle of maximum area and ensure actual outer radius one. The scaled models give every radius and attain equality. Conversely equality forces $V=V_q$ and equality in Theorem~\ref{main}, proving the classification.

For $w=V_q/V_c-1$, \eqref{refD} gives $J_*(V_q)/V_q=1/4+w/4-w^2/6+O(w^3)$. On the other hand $1/q^2=1/4+d/4+3d^2/16+O(d^3)$. Thus $w=d+17d^2/12+O(d^3)$, and the claim follows from $g=w/(1+w)$ at equality.
\end{proof}
\section{A stability estimate uniform up to the disk}
In the setting of Theorem~\ref{main}, write
\[
 s=\sqrt{1-h^2},\quad b=b(h),\quad m=3b=\pi-V,\quad
 G=J_*(V)-J(K),\quad I(B)=\int_B(1-|z|^2)\,dA.
\]
Here and in the sequel we suppress the dependence of $h$ on $V$. We use $c,C$ for positive absolute constants, which may change from line to line. Two-sided comparison by such constants is denoted by $\asymp$. For $V<\pi$, let $E$ be the least area of $D\setminus K$ left uncovered by at most three circular caps in $D$, each of area at most $b$ and disjoint from $\operatorname{int} K$. The caps may overlap. Empty caps are permitted. This minimum is attained by compactness of the possible directions and offsets, since intersections of the boundaries have zero area.

\begin{theorem}\label{stability}
For $V_c\le V<\pi$ one has
\begin{equation}\label{capsdef}
                           c s^2 E\ \le\ G\ \le\ s^2 E .
\end{equation}
For one and the same rotation $Q$ about zero,
\begin{align}
 |K\mathbin{\triangle} Q T_h|&\le C G/s^3,\label{areaest}\\
 d_H(K,Q T_h)&\le C\left(\sqrt{G/s}+G/s^4\right),\label{distest}
\end{align}
where $d_H$ is Hausdorff distance. The orders in \eqref{areaest} and both regimes in \eqref{distest} are attained as $s\to0$.
\end{theorem}

Write $F(u)$ for the integral $I$ of a single cap of area $u$ with positive offset. In formulas for such a cap the variables $h,s$ correspond to $u=b(h)$. By integrating along the chord we have
\begin{align}
 u&=2\int_0^s\frac{v^2\,dv}{\sqrt{1-v^2}},&
 F(u)&=\frac43\int_0^s\frac{v^4\,dv}{\sqrt{1-v^2}},\nonumber\\
 F'(u)&=2s^2/3,& F''(u)&=2h/(3s).\label{fpr}
\end{align}
In particular, $m\asymp s^3$ and as $u\to0$,
\[
 F(u)\sim 4s^5/15\sim C_0u^{5/3},\qquad C_0=\frac25(3/2)^{2/3}.
\]
Since the compared bodies have equal area, $G=3F(b)-I(D\setminus K)$. For three optimal caps let $u_i$ denote their areas and $\Delta'$ their summed area minus the area of their union. The density on the caps is at most $s^2$. Thus
\[
 G\le\sum_i(F(b)-F(u_i))+s^2\Delta'
 \le s^2\left(\tfrac23\sum_i(b-u_i)+\Delta'\right)\le s^2 E.
\]

We prove the lower estimate and the distance estimates along sequences. Write $r$ for the minimum support value of $K$, so $rD\subset K$. The centroid is interior, and compactness in Hausdorff distance with the area bound gives a uniform positive lower bound on $r$. The missing area is at least $b(r)$, hence $1-r=O(s^2)$. If $G/(s^2m)$ stays bounded below by a positive constant, use $E\le m$, the area difference bound $2m$ and the Hausdorff bound $O(s^2)$. The case $G=0$ follows from Theorem~\ref{main}. Thus if the uniform estimates were false, after passage to a subsequence it would suffice to consider
\begin{equation}\label{near0}
             0<G=o(s^2m),\qquad h\longrightarrow h_\infty\in[1/2,1].
\end{equation}
We first locate three large support caps, then estimate the cost of what remains outside them.
\section{Three support caps at small relative deficit}
Let $\rho$ be the radial function of $K$, expressed as a function of angle. A local minimum $\rho(\xi)=d$ yields a support with normal $e^{i\xi}$ and offset $d$. Indeed a supporting line there must also support a small arc of radius $d$ about zero through the point, and so has that normal. We will locate three such minima with normals approaching an equilateral triple, with cap areas $b_i\sim b$.

If $h_\infty<1$, pass to a Hausdorff limit. It is a rotated model by Theorem~\ref{main}. Radial convergence is uniform, by the common inner disk and the support inequalities for inclusion of convex bodies. Take minima in three fixed small sectors about the limiting normals. They occur in the interiors and converge to the three strict local minima of the model, also for $h_\infty=1/2$.

Now suppose $s\to0$. Write $f=1-\rho^2$, $H=\max f$ and $d\mu=f(\theta)\,d\theta/2$. By the support cap at a global radial minimum,
\[
 H\le(3m/2)^{2/3},\quad \mu(\mathbb S^1)=m,\quad
 I(D\setminus K)=\tfrac14\int f^2.
\]
Set $T=m^{5/6}$. Each component $U$ of $\{f>T\}$ has length at most $2m/T=o(1)$. On this interval put
\[
 u=f-T,\qquad a=\max u,\qquad M=\tfrac12\int_U u,\qquad
 B=\tfrac14\int_U u^2,\qquad c_0=\sqrt{1-H}.
\]
At $\theta\in U$ let the support at the radial endpoint have offset $p$ and normal angle $\alpha$. The shorter arc from $\theta$ to $\alpha$ belongs to $U$, since on it
$f(\psi)\ge1-p^2\sec^2(\psi-\alpha)\ge f(\theta)$. Hence $p^2\ge1-T-a$. The radial function is Lipschitz, for its reciprocal is the support of the polar. At a differentiability point differentiate the touching radial bound to find
\[
 |u'|=2\rho^2\sqrt{\rho^2-p^2}/p\le 2\sqrt{a-u}/c_0.
\]
Consequently, for continuous $g\ge0$,
\[
 \int_U g(u)\,d\theta\ \ge\ c_0\int_0^a\frac{g(v)}{\sqrt{a-v}}\,dv .
\]
To see this, take a primitive of $g(v)\min\{N,1/\sqrt{a-v}\}$ and apply the chain rule on both sides of a maximum, then let $N\to\infty$. Taking $g(v)=v$ and $g(v)=v(a-v)$ gives
\[
 M\ge(2c_0/3)a^{3/2},\qquad B\le aM/2-c_0 a^{5/2}/15 .
\]
The derivative of the last right side in $a$ is at least $M/4$ up to $a_*=(3M/(2c_0))^{2/3}$. We have obtained
\begin{equation}\label{peak}
                B+M(a_*-a)/4\le C_0c_0^{-2/3}M^{5/3}.
\end{equation}

Both complex moments of the missing set vanish. Replacing its points by their radial projections onto the circle costs at most $I(D\setminus K)$ in each moment, since $1-r^j\le 1-r^2$ for $0\le r\le1$, $j=1,2$. Use the nonnegative kernel
\[
            P_2(t)=|1+e^{it}+e^{2it}|^2=3+4\cos t+2\cos(2t).
\]
Its integral against $\mu$ after any shift is $3m+O(mH)$. On $U$, after shifting to center at any point of $U$, it is at least $9-O((m/T)^2)$. Thus each $\eta_U=M/m$ is at most $L_0=1/3+O(m^{1/3})$ and $\sum_U\eta_U\le1$.

Replacing $f$ by $(f-T)_+$ costs at most $mT=o(m^{5/3})$ in the integral of its square divided by four. By \eqref{near0}, $\sum_U B\sim 3F(m/3)$. Summing \eqref{peak} now forces
\[
 \sum_U\eta_U^{5/3}\longrightarrow 3^{-2/3},\qquad
 \sum_U M(a_*-a)=o(m^{5/3}).
\]
Indeed $\sum\eta_U^{5/3}\le L_0^{2/3}\sum\eta_U\le L_0^{2/3}$. In particular $\sum\eta_U\to1$ and $\sum\eta_U(L_0^{2/3}-\eta_U^{2/3})\to0$. All components with $\eta_U\le1/4$ together carry vanishing relative mass. There are exactly three larger components for all sufficiently late members of the sequence, each with $\eta_U\to1/3$. Their maxima satisfy $a\sim a_*\sim s^2$.

Center $P_2$ at the maximum point of one such component. That component alone contributes $(3+o(1))m$. The peaks of the other two must therefore approach the two zeros relative to it, since the components shrink to points and have positive limiting mass fractions. Applying this to each of the three separates them in pairs by angles tending to $2\pi/3$. Their support caps have areas asymptotic to $b$ by \eqref{fpr} and $T=o(s^2)$. This completes the location argument.
\section{Moment equations and the thickness of the uncovered region}
After rotation and ordering, write the three unit normals as
$\nu_i=\omega_i e^{it_i}$ with $\omega_i$ the three cube roots of unity,
$\sum t_i=0$ and $t_i=o(1)$. Let $d_i$ be the offsets, $s_i=\sqrt{1-d_i^2}$, $b_i=b+x_i=b(d_i)$. Then $s_i\sim s$, $x_i=o(m)$ and $|d_i-h|\le C|x_i|/s$. Set
\[
 P=D\cap\bigcap_{i=1}^3\{z:\nu_i\cdot z\le d_i\},\qquad
 R=|P\setminus K|,\qquad
 A=\sum_i|x_i|+m\sum_i|t_i|.
\]
Write $\Delta=\sum b_i-|D\setminus P|$ for the area overcount from the caps. At the disk end $\Delta=0$ for sufficiently large indices. In the other case, on the overlap of any two caps the two nonnegative coordinates $\nu_i\cdot z-d_i,\nu_j\cdot z-d_j$ sum to at most
\[
 |\nu_i+\nu_j|-d_i-d_j\le C A ,
\]
because $2h\ge1$ and $m,s$ stay bounded away from zero here. The coordinate determinant stays away from zero. Thus $\Delta=O(A^2)$, including at the triangle end. In both cases $\sum x_i=\Delta-R$, whence $R=o(m)$.

The first two complex moments of a single cap of area $b$ with normal 1 are
\[
 w=2s^3/3,\qquad hw,\qquad \frac{dw}{db}=h,\quad
 \frac{d(hw)}{db}=\ell=(4h^2-1)/3.
\]
These identities follow by integrating across the chord. Let $X=\sum\omega_i x_i,\ Y=\sum\omega_i t_i$. The missing set has zero first and second moments. Expand the first and the conjugate second moment, adding the integrals over $P\setminus K$ and correcting for multiple coverage:
\begin{align}
 hX+iwY&=-\int_{P\setminus K}z\,dA+O(\Delta)+o(A),\label{eqf}\\
 \ell X-2ihwY&=-\int_{P\setminus K}\bar z^2\,dA+O(\Delta)+o(A).\label{eqs}
\end{align}
Indeed the derivatives in area are uniformly continuous up to zero area. The angular errors are bounded by $C\sum_i(m t_i^2+|x_it_i|)$. Since $2h^2+\ell=(10h^2-1)/3\ge1/2$ and $w\asymp m$, the two equations determine $X$ and $wY$ to order $R+o(A)$. For three real numbers $a_i$, $3a_i=\sum a_j+2\operatorname{Re}(\bar\omega_i\sum\omega_j a_j)$. Applying this identity and absorbing the error gives
\begin{equation}\label{ma}
                 A\le C R,\qquad \Delta=O(R^2).
\end{equation}
If $R=0$, this already gives equality in Theorem~\ref{main}, contrary to \eqref{near0}.

We require the following thickness bound before passing to thin strips:
\begin{equation}\label{thick}
                  q_0=d_H(P,K)\le C\sqrt{sR}=o(s^2).
\end{equation}
In a direction where the support difference is maximal choose a supporting point of $P$. It is the apex of a triangle with base the chord of $rD$ at offset $r-c_1s^2$, parallel to the support lines. Here $c_1>0$ is a fixed sufficiently small constant in view of the uniform lower bound for $r$. Its base length is at least $c s$ and its height at most $Cs^2$. The similar triangle above the support of $K$ has area at least $c q_0^2/s$ and lies in $P\setminus K$ up to a null set. This proves \eqref{thick}. With $\gamma=q_0/r$ we have $(1-\gamma)P\subset K$ by comparing support functions.
\section{The cost of residual area}
Fix $0<a<1$. In the orthonormal coordinates $x,y$ normal and tangent to chord $i$, the strip
\[
             |y|\le as,\qquad d_i-2\gamma\le x\le d_i
\]
lies in $P$ for all sufficiently late members of the sequence. The disk margin in squared radius is at least $(1-a^2+o(1))s^2$. Each other support inequality has slack at least
$3h/2-(\sqrt3/2)as+o(1)\ge 3(1-a)/4+o(1)$.
In particular these three strips are pairwise disjoint. The lower edge lies in $K$, since after division by $1-\gamma$ it still belongs to $P$. Thus the area of $P\setminus K$ in this strip has thickness
\[
        g_i(y)=d_i-\max\{x:(x,y)\in K\},\qquad
        0\le g_i\le 2\gamma,\quad g_i(0)=0 .
\]
The last identity uses the radial contact in the direction $\nu_i$. The function is convex. On each side the quotient $g_i(\pm y)/y$ is nondecreasing for $y>0$. Comparing the two increasing functions $y^2$ and this quotient against the measure $y\,dy$ gives
\[
             \int_{-as}^{as}y^2g_i(y)\,dy
        \ \ge\ \frac{a^2s^2}{2}\int_{-as}^{as}g_i(y)\,dy .
\]
Indeed the integral of the product of their differences over two independent copies of the measure is nonnegative. On the strip the density is at most $s_i^2-y^2+4\gamma$. Off the strips any point of $P\setminus K$ violates a constraint of $(1-\gamma)P$. It either has radius above $1-\gamma$, or has $x>(1-\gamma)d_i$ for some $i$ and $|y|>as$ in that frame. Its density is at most $(1-a^2+o(1))s^2$. If the fraction of $R$ in the three strips is $\beta_a$, we obtain
\begin{equation}\label{density}
 \frac{I(P\setminus K)}{s^2R}
 \ \le\ (1-a^2/2)\beta_a+(1-a^2)(1-\beta_a)+o(1).
\end{equation}
In particular the upper limit is at most $1/2$, by taking $a\uparrow1$ after the limit.

Use \eqref{fpr} and \eqref{ma}. The quadratic error in replacing $\sum F(b_i)$ by $3F(b)+F'(b)\sum x_i$ is $O(R^2/s)=o(s^2R)$. The overcount of $I$ is bounded by $C s^2\Delta=o(s^2 R)$. Hence
\begin{equation}\label{cost}
 G=(2/3+o(1))s^2R-I(P\setminus K)\ \ge\ (1/6-o(1))s^2R.
\end{equation}
Shrinking each cap of area larger than $b$ to area $b$ leaves at most $R+\sum(x_i)_+\le CR$ uncovered. This proves the lower estimate in \eqref{capsdef}.

For the area comparison, shifting a cap normal through angle $v$ at fixed offset $h$ costs at most $s^2|v|$ in symmetric difference. Its radial area density as a function of angle rises from zero to $s^2/2$ and falls back to zero, so this follows by integration of the absolute derivative. Changing its area costs exactly the area change. For the rotation fixed in \eqref{eqf} we therefore have
\[
        |K\mathbin{\triangle}T_h|\le R+\sum_i(|x_i|+s^2|t_i|)
                \le C R/s .
\]
To bound $d_H(P,T_h)$, for $z\in D$ the positive part of $z\cdot e^{iv}-h$ is Lipschitz in $v$ with constant $s$, by differentiating on its positive set. Similarly use $s_i$ at offset $d_i$. Thus the constraints of either set are violated on the other by at most $C\sum_i(|x_i|/s+s|t_i|)\le CR/s^2$. Scaling toward zero by a factor $1-O(R/s^2)$ removes all violations, since the offsets stay positive and bounded below. By \eqref{thick},
\[
                d_H(K,T_h)\le C\big(\sqrt{sR}+R/s^2\big).
\]
Together with \eqref{cost}, this proves the estimates of Theorem~\ref{stability}.
\section{Sharp angular drift and an area profile}
We can sharpen \eqref{areaest} at the disk end. Put
\[
 L_A=\min_Q |K\mathbin{\triangle}QT_h|,\qquad
 \Phi(v)=
 \begin{cases}v-v^3/12 & 0\le v\le 2,\\ 4/3 & v\ge 2.\end{cases}
\]
Here and below $Q$ ranges over rotations.
\begin{theorem}\label{profile}
Along any sequence with $s\to0$ and $0<G=o(s^5)$,
\begin{equation}\label{envelope}
 L_A\le 2s^3\Phi\left(\frac{\sqrt3\,G}{2s^6}\right)
                  +o\big(\min\{s^3,G/s^3\}\big).
\end{equation}
The bound is attained to the indicated precision for every prescribed limit of $G/s^6$ in $[0,\infty]$. In particular the sharp upper limit of $s^3 L_A/G$ is $\sqrt3$.
\end{theorem}

Let $\sigma$ be normalized area on $P\setminus K$. Subtracting \eqref{eqs} from \eqref{eqf} and using \eqref{ma} now gives
\begin{equation}\label{angles}
 \frac{s^3 t_i}{R}=\frac13\operatorname{Im}
       \left(\bar\omega_i\int(\bar z^2-z)\,d\sigma\right)+o(1).
\end{equation}
On the three strips of \eqref{density} the integrand tends uniformly to zero, since $\bar\omega_j^2=\omega_j$. Everywhere else it has modulus at most two. Write $W=\max t_i-\min t_i$. Then
\[
 \frac{s^3W}{R}\le\frac2{\sqrt3}(1-\beta_a)+o(1),\qquad
 \frac{G}{s^2R}\ge\frac23(1-\beta_a)+\frac16\beta_a-(1-a^2)+o(1).
\]
By \eqref{cost} we can let $a\uparrow1$ after taking upper limits, obtaining
\begin{equation}\label{width}
                       W\le(\sqrt3+o(1))G/s^5.
\end{equation}

Two area-$b$ caps whose normals are at angle $v\in[0,\pi]$ have symmetric difference of area
\[
 f_s(v)=2\int_0^{\min\{v/2,\arccos h\}}(1-h^2\sec^2 u)\,du
       =\begin{cases}v-2h^2\tan(v/2)&v\le2\arccos h,\\
                        2b&v\ge2\arccos h.\end{cases}
\]
This follows by splitting their radial profiles where they agree. It is enough here to take $s$ small. This function is nondecreasing and concave. Replace the three areas $b_i$ by $b$ at a cost at most $\sum |x_i|$. Denote the adjacent gaps of the ordered $t_i$ by $\delta_1,\delta_2$. Then
\begin{equation}\label{median}
 L_A=f_s(\delta_1)+f_s(\delta_2)+O(R)
             \le 2 f_s(W/2)+O(R).
\end{equation}
Indeed, modulo $2\pi/3$ only shifts near zero can give any overlap, and there each cap only meets its counterpart. The sum of the three costs is concave between successive shifts aligning a pair and monotone on the two outer intervals. The middle alignment is optimal by monotonicity of $f_s$. This costs at most $4b$, while no overlap costs $6b$.

Taylor expansion up to $2\arccos h=2s+O(s^3)$, followed by the constant branch, gives uniformly for $0<v\le\pi$
\[
 f_s(v)=s^3\Phi(v/s)+o(\min\{s^3,s^2v\}).
\]
For instance the Taylor error before saturation is $O(s^2v^3+v^5)$, and $\Phi'$ vanishes at 2. As $R=o(s^3)$ and $R=O(G/s^2)$, \eqref{width} and \eqref{median} prove \eqref{envelope}. When $G/s^6$ tends to infinity one may simply bound $f_s$ by $2b$.
\section{Realization of the profile}
Take any $0<r_0=o(s^3)$ and put $\eta=r_0/s^3$. Use four caps, the first three at angles $0,\pm\beta$, $\beta=2\pi/3+\eta c$, of areas $b+r_0 a,b+r_0 d,b+r_0 d$, and the fourth at angle $\pi$ of area $r_0$. For bounded $a,d,c$ and small $s$ they are disjoint. Reflection removes both imaginary equations. Write $A_1(b)=w$, $A_2(b)=hw$. The required equations are
\[
 \begin{split}
 a+2d+1&=0,\\
 \big(A_j(b+r_0a)+2A_j(b+r_0d)\cos(j\beta)
                     +(-1)^j A_j(r_0)\big)/r_0&=0,\qquad j=1,2.
 \end{split}
\]
Uniformly on bounded sets the left sides converge in $C^1$ in the three variables to
\[
 a+2d+1,\qquad a-d-\frac{2\sqrt3}{3}c-1,\qquad
                    a-d+\frac{4\sqrt3}{3}c+1 .
\]
Indeed $A_j'(b)\to1$, $A_j(b)/s^3\to2/3$ and $A_j(r_0)/r_0\to1$. The limiting affine system has invertible matrix and solution $(-1/9,-4/9,-1/\sqrt3)$. There are exact solutions approaching it. For example, subtract the equations multiplied by the inverse limiting matrix from the variable vector. On a fixed small closed ball about that solution this defines a contraction into the ball for sufficiently small $s$.

The resulting bodies have $R=r_0$ with these main caps. Since $F(r_0)=o(s^2r_0)$, they satisfy
\[
 G=(2/3+o(1))s^2r_0,\qquad
 \delta_1=\delta_2=(1/\sqrt3+o(1))r_0/s^3 .
\]
By \eqref{median} this attains \eqref{envelope}. For limits $0$, $\tau\in(0,\infty)$ and $\infty$, respectively, take $r_0=s^5$, $(3/2)\tau s^4$ and $s^{7/2}$. The first choice attains $\sqrt3$ in the normalized linear bound.

For the sequences of Theorem~\ref{profile}, the ratio $s^3L_A/G$ tends to $\sqrt3$ if and only if $G=o(s^6)$ and the probability $\sigma$ concentrates at an opposite normal $-\omega_j$, allowing the choice of $j$ to vary along the sequence. Indeed \eqref{envelope} forces $G=o(s^6)$, and then \eqref{median} gives $L_A=s^2 W+o(G/s^3)$. Equality in the limit of \eqref{width} forces the strip fraction to tend to zero for any fixed $a<1$, by applying the estimates with larger $a$ arbitrarily close to 1 and using nesting. Thus $I(P\setminus K)=o(s^2R)$ by \eqref{density}. For indices $i,k$ giving the largest and smallest angles, the mean of
\[
       \tfrac13\operatorname{Im}((\bar z^2-z)(\bar\omega_i-\bar\omega_k))
\]
must tend to $2/\sqrt3$. For such a limiting pair, the maximum on $D$ occurs at a unique opposite normal. Indeed modulus two for $\bar z^2-z$ requires $|z|=1$ and $z^3=-1$, and the ordered difference selects one of these points. By compactness this proves concentration. Conversely such concentration makes the strip fractions tend to zero, forces $s^3W/R\to 2/\sqrt3$ by \eqref{angles}, and gives the stated ratio.

Finally, $d_H$ controls the uniform distance of the radial functions up to a fixed factor for convex sets with a common fixed inner disk and bounded outer radius. This follows by dilating either body to contain the other. In the four-cap examples the radial functions of the two compared bodies agree off a union of intervals of total length $O(s)$ for every rotation. Consequently $L_A\le Cs\min_Q d_H(K,QT_h)$. Taking $s^5\le r_0\le s^4$ shows the order $G/s^4$ in \eqref{distest}, with $G$ between constant multiples of $s^7$ and $s^6$ and both endpoints attained.
\section{A sharp transition in Hausdorff distance}
We next optimize \eqref{distest} at the disk end. To avoid confusion with the mean moment, in this section write
\[
 l=\sqrt{G/s},\quad \Lambda=l/s^3,\quad \alpha=\arccos h,\qquad
 D_s(x)=\cos((\alpha-x)_+)-h\quad (x\ge0).
\]
\begin{theorem}\label{haus}
Along sequences as in Theorem~\ref{profile},
\begin{equation}\label{hfull}
 L_H=\min_Q d_H(K,QT_h)
 \le(1+o(1))\max\left\{\sqrt{3/8}\,l,\
                   D_s\left(\frac{\sqrt3\,G}{2s^5}\right)\right\}.
\end{equation}
For any prescribed values $0<G=o(s^5)$ at areas $V(h)$ with $s\to0$, this is attained up to a relative error tending to zero. The same holds separately for the right side of \eqref{envelope}.
\end{theorem}

In particular, at bounded $\Lambda$ the sharp bound divided by $l$ is
$\max\{\sqrt{3/8},\sqrt3\,\Lambda/2\}+o(1)$. The change between the two arises at $G\sim s^7/2$. There is also saturation once the angular scale reaches the half-width of a cap.

Let $H=P\setminus K$, $D(u)=h_P(u)-h_K(u)$ for the support functions, $\phi_i=\arg\nu_i$ and $\alpha_i=\arccos d_i$. We have
\begin{gather*}
 R\asymp l^2/s,\qquad l=o(s^2),\qquad D(u)=O(l)\quad (|u|=1),\\
 |d_i-h|=O(l^2/s^2)=o(l),\qquad |\alpha_i-\alpha|=o(l/s).
\end{gather*}
Here \eqref{cost} gives the two-sided comparison, \eqref{thick} gives the support bound and \eqref{ma} controls the offsets.

\paragraph{Cost at a corner.}
For either sign $\sigma=\pm1$, let $u=e^{i(\phi_i+\sigma p\alpha_i)}$, $0\le p\le1$. This is the normal cone of a corner between chord and circle. When $p$ tends to an interior value, $H$ contains, up to boundaries, a triangle $A$ of area
\begin{equation}\label{wed}
 |A|=\frac{D(u)^2\sin(\alpha_i+\tau/2)}
 {2\sin(p\alpha_i)\sin((1-p)\alpha_i+\tau/2)}
 =(1+o(1))\frac{D(u)^2}{2sp(1-p)},\qquad \tau=\sqrt l .
\end{equation}
Indeed from the corner take the segment along the chord toward its midpoint and the segment to the next point at angular distance $\tau$ along the exposed circle. Cut both at a loss of $D(u)$ in projection onto $u$. Both segments are long enough since $l/s=o(\tau)$ and $\tau=o(s)$. The projection rates and the sine of the included angle give \eqref{wed}. Such triangles lie within $O(l/s)$ of their corners and are disjoint for distinct corners.

If $p\to0$ or $p\to1$, then $D(u)=o(l)$. On this cone the support function of $P$ is linear, so $D$ is concave and positively homogeneous. For instance, for $p<\epsilon<1$ decomposition in the directions at $p$ and 1 gives
\[
 D(u(\epsilon))\ge
 \frac{\sin((1-\epsilon)\alpha_i)}{\sin((1-p)\alpha_i)}D(u(p)).
\]
At fixed $\epsilon$, \eqref{wed} bounds the upper limit of $D(u(\epsilon))/l$ by $C\sqrt{\epsilon(1-\epsilon)}$. Let $\epsilon$ decrease to zero. The other endpoint follows in reverse order. On the remaining circular arcs at least half the cap at offset $1-D(u)$ lies in $P$ for small $s$. Indeed on one side of the point there is a full exposed arc of length bounded below, and the origin belongs to $P$. Thus here $D(u)=O(R^{2/3})=o(l)$.

\paragraph{Accounting for the angles.}
Let $B$ consist of the residual area in the three central strips of the argument for \eqref{density}, now with half-length $(1-\eta)s_i$ and thickness $2\gamma$, where $\eta=(l/s^2)^{1/4}$. That argument applies since $\gamma=O(l)$, $\eta s^2/l\to\infty$ and the other chord constraints have fixed slack. Also $\eta s\gg l/s$, so the strips miss any two of the triangles just constructed at distinct corners. We have
\[
 G\ge \tfrac23s^2|H\setminus B|+\tfrac16s^2|B|+o(G).
\]
On $B$ and on any two such triangles $A_1,A_2$, the integrand $\bar z^2-z$ is uniformly $o(1)$. Allow empty triangles for endpoint or baseline constraints. Apply \eqref{angles} to bound the contribution of the remaining area. For any $i,j$,
\begin{align}
 s^3|t_i-t_j| &\le \tfrac2{\sqrt3}
       (|H\setminus B|-|A_1|-|A_2|)+o(R),\nonumber\\
 \frac{s}{l}|t_i-t_j|&\le \sqrt3\,\Lambda(1-y+o(1)),\qquad
 y=\frac{2s^2}{3G}(|A_1|+|A_2|)\le1+o(1).\label{share}
\end{align}
\section{Optimizing the comparison rotation}
\paragraph{Bounded $\Lambda$.}
Let $\beta_i=st_i/l$. They are bounded by \eqref{width} since their sum is zero. Consider a rotation through $z_0l/s$ with $z_0$ real and bounded. In a normal cone as above with $p$ tending to an interior point, the model support minus $h_K$ in units of $l$ is
\begin{equation}\label{supmodel}
                 D(u)/l+\sigma(1-p)(\beta_i-z_0)+o(1).
\end{equation}
Indeed the support near a model chord with angular displacement $v$ from its normal is $\cos((\alpha-|v|)_+)$. Differentiate on the appropriate side, using $l/s=o(s)$ and $|\alpha_i-\alpha|=o(l/s)$. At $p\to0$ the absolute difference is bounded above in these units by $|\beta_i-z_0|+o(1)$, using the Lipschitz constant $s$ and the endpoint estimate. At $p\to1$ and on the exposed arcs it is $o(1)$, by the vanishing derivative at the arc and the same endpoint estimates. Negative differences throughout are bounded in magnitude by the largest $|\beta_i-z_0|+o(1)$, since $D\ge0$. All these bounds hold for varying bounded $z_0$. Passing to subsequences of directions gives the corresponding upper bound for the supremum.

To bound that supremum minimize the maximum of the affine functions
\[
             d+a(\beta_i-z_0),\qquad e+b'(z_0-\beta_j).
\]
Here $d=D(u)/l$, $a=1-p$ for a positive corner, and $e,b'$ are the analogous quantities for a negative corner. Include the two baseline constraints at each index with intercept zero in the shifted variable and slopes of magnitude one. The minimum is attained at a bounded $z_0$ since at zero all constraints are bounded and the baselines grow. Apart from constraints with zero slope, which have value $o(1)$, the minimum equals the supremum over all opposing pairs of
\begin{equation}\label{pairang}
         \frac{b'd+ae+ab'(\beta_i-\beta_j)}{a+b'} .
\end{equation}
In fact each decreasing constraint places a lower bound on $z_0$ for any proposed maximum, and each increasing constraint an upper bound. Their intervals have common intersection exactly when every such lower bound is at most every upper bound.

Take asymptotically worst pairs with convergent $a,b'$ along a subsequence. If either tends to zero then \eqref{pairang} tends to zero by the endpoint bounds. Otherwise take the corresponding triangles of \eqref{wed}. They are at distinct corners even if $i=j$. A baseline or a parameter tending to one has normalized loss $o(1)$ and uses no triangle. For the remaining terms,
\[
              \frac{d^2}{3a(1-a)}+\frac{e^2}{3b'(1-b')}\le y+o(1)
\]
with omitted terms set equal to zero. Set $x=ab'/(a+b')\in[0,1/2]$. By Cauchy--Schwarz and \eqref{share}, \eqref{pairang} is at most
\[
 \sqrt3\left(\sqrt{x(1-2x)y}+\Lambda x(1-y)\right)+o(1).
\]
Indeed $(a(1-a)b'^2+b'(1-b')a^2)/(a+b')^2=x(1-2x)$. Now
$\sqrt{x(1-2x)y}\le(1-2x+2xy)/\sqrt8$. Up to $o(1)$ the resulting expression is a convex combination of $\sqrt{3/8}$ and $\sqrt3\,\Lambda/2$. This proves the asserted bound since $D_s(\sqrt3 G/(2s^5))/l=\sqrt3\,\Lambda/2+o(1)$ for bounded $\Lambda$.

\paragraph{Unbounded scale.}
It suffices to consider $\Lambda\to\infty$. Replace all offsets of $P$ by $h$, obtaining $P_0$. Then $d_H(P,P_0)=O(R/s)$. We claim
\begin{equation}\label{midrange}
                     \min_Q d_H(P_0,QT_h)=D_s(W/2).
\end{equation}
For one chord the support profile increases by $D_s(v)$ from its minimum at angular distance zero. The function $D_s$ is nondecreasing and concave with value zero at zero, so a shift of magnitude $v$ costs at most $D_s(v)$ and this value occurs at the center. Aligning at the midrange of the three shifts gives the upper bound. For the reverse bound, a distance strictly below $1-h$ requires each center to lie in a corresponding interval of angular half-width $\alpha$ in the other model. After a cyclic relabeling their differences are $t_i$ minus one common shift, with maximum magnitude at least $W/2$. Testing at their centers proves the claim.

Since $l+R/s=o(\min\{s^2,G/s^4\})$ in this case, \eqref{width}, \eqref{midrange} and concavity give \eqref{hfull}. The two subsequence arguments together cover all sequences.
\section{Prescribed deficit and a one-corner example}
We impose the area, both moments and an exact deficit $g_0>0$ with $g_0=o(s^5)$. In this construction $l=\sqrt{g_0/s}$ and $\Lambda=l/s^3$. Put $\rho_0=3g_0/(2s^2)=o(b)$. Take areas $b_i=b(1+u_i)$ and normals $\omega_i e^{iv_i}$, $\sum v_i=0$, with $\omega_1=1$, and let $\|(u,v)\|\le C_2\rho_0/b$ for a sufficiently large fixed $C_2$. The three caps are disjoint. For $r_1\in[1/2,2]$ impose one of two extra cuts on $P$:
\par\noindent (i) Remove a cap at $-1$ of area $r_1\rho_0$.
\par\noindent (ii) At the positive corner of chord 1, take the normal at fraction $p=2/3$ of its normal cone measured from the chord normal. Move the supporting line inward by $\delta=\sqrt{3p(1-p)r_1g_0/s}$.
\par
Let $H$ be the extra region removed. In each case, uniformly on the indicated parameter set,
\begin{equation}\label{addcut}
              |H|=(r_1+o(1))\rho_0,\qquad I(H)=o(s^2\rho_0).
\end{equation}
For the circular cap this follows from \eqref{fpr}. For the corner, sandwich the region between the triangle of \eqref{wed} with depth $\delta$ and the outer triangle from the entire supporting wedge, given by the same formula with $\tau=0$. Their areas are both asymptotic to $\delta^2/(2sp(1-p))$. With $C$ the corner and $\nu$ the chord normal, points of the wedge triangle are $C-a i\nu+b' i C$ with $a,b'\ge0$ at most $O(l/s)$. Thus $1-|z|^2\le2s_1 a=O(l)$. The support loss at the chosen normal is exactly $\delta$, and $d_H(P,K)=\delta$. Translating each removed point by $-\delta$ times that normal moves it into the disk, decreases its chord projection, preserves the other two inequalities by fixed slack and satisfies the cut. The corner moves onto the new line. The chord midpoint survives, since its projection loss before cutting is $s_1\sin(p\alpha_1)>\delta$.

Use the five real coordinates in
\[
 \mathcal M_s(u,v)=\left(\sum_i u_i,\
 \sum_i\frac{A_1(b_i)}b\omega_i e^{iv_i},\
 \sum_i\frac{A_2(b_i)}b\omega_i^2 e^{2iv_i}\right).
\]
The derivative converges uniformly on a fixed small neighborhood to that of the map with both ratios replaced by $1+u_i$. At zero the limiting linearization is
\[
 \left(\sum u_i,\quad \sum\omega_i(u_i+iv_i),\quad
                         \sum\omega_i^2(u_i+2iv_i)\right).
\]
It is invertible by conjugating the last coordinate, subtracting and using $\sum v_i=0$. Thus $\mathcal M_s$ has a continuous inverse on a uniform neighborhood of zero with uniformly bounded Lipschitz constant, by the same contraction argument as for the four caps.

Set $c_H=(|H|,\int_H z,\int_H z^2)/b$ with area measure understood, and
\[
 E_0=\tfrac23 s^2|H|-I(H)
   -\sum_i\big(F(b_i)-F(b)-F'(b)(b_i-b)\big).
\]
All entries vary continuously since the boundaries have zero area. The sum is $O(\rho_0^2/s)=o(g_0)$, so $E_0/g_0=r_1+o(1)$ uniformly. For a sufficiently large fixed $C_2$ and all sufficiently small $s$ along the sequence, the map
\[
 ((u,v),r_1)\ \longmapsto\
       \left(\mathcal M_s^{-1}(-c_H),\, r_1+1-E_0/g_0\right)
\]
takes the given closed ball times $[1/2,2]$ into itself. Brouwer's fixed point theorem gives an exact solution. The first component fixes the total area and the two moments, so $E_0=G$ there. The last gives $G=g_0$ and $r_1\to1$.

For the fourth cap the residual measure concentrates at $-1$. By \eqref{angles} the normalized shifts $s^3v_i/\rho_0$ tend to $0,1/\sqrt3,-1/\sqrt3$ in some order. Thus the example attains \eqref{envelope} with the exact prescribed deficit, and $W\sim\sqrt3 G/s^5$. The extra cap costs $O(\rho_0^{2/3})=o(l)$ in Hausdorff distance. By \eqref{midrange} this realizes the angular term of \eqref{hfull} to relative precision whenever that term dominates.

For the corner cut it suffices to consider bounded $\Lambda$. The residual measure concentrates at 1. Thus $v_i=o(\rho_0/s^3)$ by \eqref{angles}, so $s|v_i|=o(l)$ and $d_H(P,T_h)=o(l)$. Any minimizing rotation has angle $|\theta|=O(l/s)$ modulo $2\pi/3$, by testing the support of $T_h$ against its rotate at a chord normal and using $d_H(K,T_h)=O(l)$. Testing at a surviving chord normal and at the cutting normal then gives
\[
 d_H(K,Q_\theta T_h)\ge
 \max\{s|\theta|,\delta-(1-p)s|\theta|\}+o(l)
                         \ge\delta/(2-p)+o(l).
\]
As $\delta/l\to\sqrt{3p(1-p)}$ this gives $\sqrt{3/8}$ for $p=2/3$. This proves the sharpness assertions in Theorems~\ref{stability} and \ref{haus}.
\section{Stability for free triangles}
Return to the notation of Theorem~\ref{free}. Write $K=K_0/q$, $V=|K|$, $h_q=h(V_q)$,
$s_q=\sqrt{1-h_q^2}$ and $D_g=g-(1-V_c/V_q)$. Put $\ell_*(V)=J_*(V)/V$. Its derivative extends continuously to the closed interval and is positive there by \eqref{refD} and \eqref{refJ}. Thus
\begin{align}
 G&=V(\ell_*(V)-\ell_*(V_q))\asymp V-V_q,\nonumber\\
 D_g&=\frac{V_c(V-V_q)}{VV_q}+\frac{V_c-A_\triangle(K)}{V}.\label{dg}
\end{align}
As $G\le3F(b)=O(s^5)$, $s_q\asymp s$. The two models are nested, with area difference $V-V_q$ and Hausdorff distance at most $C(V-V_q)/s_q$ by the offset derivative and the common inner disk. For $q>\sqrt2$ Theorem~\ref{stability} therefore gives one rotation $Q$ such that, with $d=d_H(K,QT_{h_q})$,
\[
 D_g\ge c\left(V_c-A_\triangle(K)+s_q^3|K\mathbin{\triangle}QT_{h_q}|
                      +\min\{s_q d^2,s_q^4d\}\right).
\]
In particular the two Hausdorff scales meet at $d\asymp s_q^3$. By \eqref{refJ},
\[
         s_q^3=\frac{V_q}{h_q}\left(\frac12-\frac1{q^2}\right)
              \asymp q-\sqrt2.
\]

\begin{corollary}\label{isoenv}
Let $q\downarrow\sqrt2$, $0<D_g=o(s_q^5)$ and $c_*=\pi^2/(2V_c)$. Then the sharp upper bounds \eqref{envelope} and \eqref{hfull} hold for $K$ compared with rotations of $T_{h_q}$, replacing $s,G$ by $s_q,c_*D_g$ throughout. Each is asymptotically attainable for any such prescribed $q,D_g$.
\end{corollary}
\begin{proof}
By $\ell_*'(\pi)=1/(2\pi)$ and \eqref{dg},
$G=(1/2+o(1))(V-V_q)\le(c_*+o(1))D_g$, and $s\sim s_q$. Both profiles are nondecreasing in $G$, with changes of relative order $o(1)$ under relative perturbations of $G$ of that order by concavity of their individual terms. For the angular expression the same follows under $s\sim s_q$ from
\[
 D_s(x)=2\sin\left(\alpha-\tfrac12\min\{x,\alpha\}\right)
              \sin\left(\tfrac12\min\{x,\alpha\}\right).
\]
Changing the model costs $O(G)$ in area and $O(G/s)$ in Hausdorff distance. These are negligible on the respective scales. Equality at $G=0$ is harmless.

Conversely set $V=(1/V_q-D_g/V_c)^{-1}$, which lies below $\pi$ for sufficiently small $s_q$, and prescribe $G$ by \eqref{dg}. Use the exact constructions above. Both retain the three points $e^{i\pi/6}\omega_i$ of the circle since all cut directions stay a fixed angle away. Thus $A_\triangle(K)=V_c$ and the outer radius is one. The body $qK$ has the required covariance, radius and loss, with $G\sim c_*D_g$. This proves separate attainability.
\end{proof}
\section{The shape of the sharp loss curve}
We now analyze the right side of Theorem~\ref{free}. The notation in the next sections is local. Set
\[
 \delta=2-\sqrt2,\qquad G(d)=1-\frac{V_c}{V_{2-d}},
           \qquad 0\le d\le\delta .
\]
This is the least loss for a prescribed radius deficit $d$. An observed loss can be larger.

\begin{theorem}\label{weight}
The function $G$ is continuously differentiable on the closed interval with one-sided endpoint derivatives, and analytic on $[0,\delta)$. Its first derivative is H\"older continuous with optimal exponent $2/3$. Moreover
\begin{equation}\label{g3}
            G'''(d)\le -\frac{10}{9}\left(\frac{2}{2-d}\right)^6,
                    \qquad 0\le d<\delta .
\end{equation}
Equality holds only at zero. With this constant, six is the largest possible integer exponent.
\end{theorem}

The theorem leaves the best real exponent open. The following proof gives the full integer comparison, including the two-variable polynomial checks.

\begin{proof}
Write $c$ for the cutting distance formerly denoted by $h$. Define the new parameter $w$ by
\[
 u=w^2,\qquad a=4-3u,\qquad c=\sqrt a/2,\qquad 0\le w\le 1 .
\]
The triangle corresponds to $w=1$. Set
\begin{align*}
 P&=\frac{V(c)}{V_c}=1+3\int_w^1\frac{t^2}{c(t)}\,dt,
 &p&=c/P,&r&=w^3p,\\
 h&=1-r,& b&=1-u+r,& q&=\sqrt{2/h}.
\end{align*}
Indeed \eqref{refD} gives the integral and \eqref{refJ} gives this radius. In these variables $d=2-q$ and $G=1-1/P$.

With subscripts indicating differentiation,
\[
      ap_w=3wp(4wp-1),\qquad
      4wc-P=1-4\int_w^1 c(t)\,dt .
\]
The second identity follows from the derivative $4c$ and the value at one. Its right side increases from a negative to a positive value. Thus $p$ decreases and then increases. Since $P(0)>2$ and $p(1)=1/2$, its maximum is $1/2$. To bound the minimum, divide $[25/39,1]$ into two equal pieces. By concavity of $c$, the two integral averages are bounded above by the values at $19/26$ and $71/78$. These are strictly below $775/1000$ and $616/1000$, respectively, by squaring. Hence
\[
   4\int_{25/39}^1c(t)\,dt<
        \frac{28}{39}\frac{1391}{1000}<1 .
\]
At the minimum $w_0<25/39$ we have $p=1/(4w_0)$. In particular
\begin{equation}\label{pbox}
                       39/100<p\le 1/2 .
\end{equation}

For $w>0$ define
\[
 R=6pub^2,\qquad H=36r-3u+2a,\qquad
 \mathcal D=a\partial_w+3wp(4wp-1)\partial_p .
\]
Along the curve, $\mathcal D$ acts as $a$ times differentiation in $w$. Direct differentiation gives
\[
       \mathcal D r=12pub,\quad
       wb\,\mathcal D R=R(bH-4ua),\quad
       q\frac{d}{dd}=-\frac{hb}{R}\mathcal D .
\]
In particular $q$ increases strictly and has nonzero derivative for positive $w$, including $w=1$. This proves the analyticity assertion by local inversion. Put $Y=G'(d)$. From $P_w=-3u/c$ and the last identities,
\begin{align*}
 Y&=\frac{\sqrt2 h^{3/2}}{Pb},&
 q\frac{Y'}Y&=3-\frac{2wha}{R},\\
 V_2&=18pwb^2-2ha,& G''&=\frac{YwV_2}{qR}.
\end{align*}
At $w=1$ these yield $G'(0)=1$ and $G''(0)=5/6$. At the other end set $M=\pi/V_c$. Then
\[
 \delta-d=\frac{w^3}{\sqrt2 M}+O(w^5),\qquad
 Y=\frac{\sqrt2}{M}(1+w^2+O(w^3)).
\]
The finite limit of $Y$ is the endpoint derivative by the mean value theorem. Since $V_2\to-8$, $G''$ is negative near $\delta$ and bounded in absolute value by a constant times $(\delta-d)^{-1/3}$. Integration gives the H\"older estimate, and the expansions show optimality.

One more differentiation yields
\begin{align}
 N_3&=\big[4wR-6uha+hb(H-a)\big]V_2-whb\,\mathcal D V_2,\label{n3}\\
 G'''&=\frac{Y N_3}{(qR)^2}
        =\frac{\sqrt2\,h^{5/2}N_3}{36p w^4 b^5\sqrt a}.\label{third}
\end{align}
At $w=1$ we have $N_3=-5/2$, giving equality in \eqref{g3}. Elsewhere it suffices to show
\[
                  -N_3>160p w^4 b^5\sqrt{2ah}.
\]
For an integer $l>0$, use $2l\sqrt{2ah}\le 2ah+l^2$ and set
\[
        F_l=-lN_3-80p w^4 b^5(2ah+l^2).
\]

We give the coefficient certificate explicitly. On an interval $[i/d_0,j/d_0]$ substitute $(i+jX)/(d_0+d_0X)$ for the variable and multiply by $(d_0+d_0X)^m$, where $m$ is its degree. Do this in both variables with independent indeterminates. Each $F_l$ has degrees $(24,7)$. Use \eqref{pbox} with denominator 100 and the endpoints of the following table.
\[
\begin{array}{c|c|r|c}
  & w &\text{positive coefficients}& \text{zero indices}\\ \hline
 F_2&[0,2/3]&200&\text{none}\\
 F_2&[8/12,9/12]&200&\text{none}\\
 F_1&[3/4,1]&199&(24,7)
\end{array}
\]
To reproduce the table directly from \eqref{n3}, let $c_{ij}$ be the coefficients before a substitution with endpoints $A/B,C/B$ in the first variable. Replace the coefficient at $(h_0,j)$ by
\[
 \sum_i c_{ij} B^{m-i}
 \sum_{v=0}^i \binom{i}{v} A^{i-v} C^v
                       \binom{m-i}{h_0-v}.
\]
A binomial coefficient outside range is zero, and $0^0=1$. Repeat for the second variable. The accompanying integer script applies the substitution by polynomial multiplication. The upper endpoints are covered by taking leading coefficients. The only possible zero on the rectangles is $(1,1/2)$. This proves \eqref{g3}.

For exponent seven take $w=2/3$. The chord bound for the concave function $c$ on $[2/3,1]$ gives
\[
 P-\tfrac52c
 =\tfrac16 c-1+4\int_{2/3}^1 c(t)\,dt
 \ge\tfrac56 c-\tfrac23>0 .
\]
Thus $39/100<p<40/100$. The same coefficient test in this interval gives eight strictly positive coefficients for $N_3+512p w^4 b^5 h$ at this fixed $w$. But exponent seven would require
\[
               -N_3\ge320p w^4 b^5h\sqrt a ,
\]
and $\sqrt a=\sqrt{8/3}>8/5$. Since $2/q>1$ at this point, every larger exponent fails as well.
\end{proof}
\section{Sharp constants and random radius deficits}
We give the quadratic consequences of Theorem~\ref{weight} and then a quantitative moment bound. Write $q_x=2-x$.

\begin{corollary}\label{quad}
The function $(G(d)-d)/d^2$ is strictly decreasing on $(0,\delta]$. In particular
\[
 d+\frac{\sqrt2-1-V_c/\pi}{(2-\sqrt2)^2}\,d^2
       \le G(d)\le d+\frac5{12}d^2 .
\]
Both constants are best possible. Equality on the left occurs at the endpoints, and equality on the right only at zero. The stronger upper bound
\[
 G(d)\le\frac4{27}+\frac{11}9d+\frac{23}{36}d^2
                  -\frac{32}{27(2-d)^3}
\]
is also strict for $d>0$.
\end{corollary}

\begin{proof}
Twice integrating $G''$ gives the ratio as the integral of $(1-t)G''(td)$ over $[0,1]$ in the interior. This is strictly decreasing by \eqref{g3}. Continuity gives the limit at each endpoint and strict comparison with the endpoint values. The coefficient on the left is positive, for example by $\pi>3.14$, $\sqrt2>1.4142$ and $\sqrt3<1.7321$. The last bound follows by integrating \eqref{g3} three times and matching value and first two derivatives at zero. At $\delta$ strictness follows already from any compact inner integration interval.
\end{proof}

By Theorem~\ref{free}, the lower bound applies to the actual area loss of any inscribed triangle. Its equality cases are the triangle itself in an equilateral body and an inscribed equilateral triangle in a disk, in the stated normalization. The two upper bounds compare optimal values.

\begin{theorem}\label{mass}
Suppose $X$ is a random variable with values in $[0,\delta]$, $\mathbb E X=m$ and $\mathbb E X^2=v$, with $0<m<\delta$. Put
\[
    s=\frac{\delta m-v}{\delta-m},\qquad t=\frac vm,\qquad
    K_a(x)=\frac{32}{27}
       \left(\frac1{q_a^2q_x^3}+\frac2{q_a^3q_x^2}+\frac3{q_a^4q_x}\right).
\]
Then
\begin{align*}
 \mathbb E G(X)-\frac{(\delta-m)G(s)+(m-s)G(\delta)}{\delta-s}
       &\ge \mathbb E\big[(X-s)^2(K_s(\delta)-K_s(X))\big],\\
 \frac mt G(t)-\mathbb E G(X)
       &\ge \mathbb E\big[(X-t)^2(K_t(X)-K_t(0))\big].
\end{align*}
The right sides are nonnegative. In the first comparison equality holds precisely for laws supported on $\{s,\delta\}$, and in the second for laws supported on $\{0,t\}$. The two uncorrected bounds for the mean of $G$ are attained by exactly these laws.

If each outcome consists of a body in the normalization of Theorem~\ref{free} and an inscribed triangle, with $X$ its radius deficit, the first comparison holds for the actual loss in place of $G(X)$. Equality then requires and suffices that the stated support condition hold and that the corresponding geometric optima be attained almost surely.
\end{theorem}

\begin{proof}
Consider a continuously differentiable function $f$ on $[0,\delta]$ with strictly decreasing second derivative on the open interval. We need a comparison valid also at the disk endpoint. For fixed $a$ put
\[
    R_a[f](x)=\frac{f(x)-f(a)-f'(a)(x-a)}{(x-a)^2}\qquad(x\ne a).
\]
Then $R_a[f](x)>R_a[f](y)$ for $x<y$ both distinct from $a$. Indeed the derivative in $u$ of
\[
 \frac{f'(a+u(x-a))-f'(a)}{x-a}
       -\frac{f'(a+u(y-a))-f'(a)}{y-a}
\]
is positive on $0<u<1$, and the difference vanishes at zero. Its integral from zero to one is the required difference of remainders. This argument uses no second derivative at an endpoint.

For $b\ne a$ the unique quadratic of degree at most two tangent at $a$ and passing through $(b,f(b))$ has quadratic coefficient $R_a[f](b)$. It lies below $f$ for $b=\delta$ and above $f$ for $b=0$, with no further contacts. As $m^2\le v\le \delta m$, we have $0\le s\le m\le t\le\delta$. Each of the stated two-point laws exists and is unique given the mean. Its second moment equals $v$, since for a law on $\{a,b\}$ it is $(a+b)m-ab$. Every quadratic has the same expectation under the original law and these two laws. Apply the tangent comparisons first with $(a,b)=(s,\delta)$, then with $(a,b)=(t,0)$.

Now take
\[
     B(x)=\frac{32}{27q_x^3},\qquad f=G+B .
\]
By \eqref{g3}, $f'''<0$ in the open interval. Direct division gives $R_a[B](x)=K_a(x)$. Subtracting the two quadratic comparisons for $B$ from the corresponding expressions for $f$ gives the displayed bounds. The strict comparisons for $f$ give the equality cases. In particular $K_a'(x)\ge5/27$, with equality only when $a=x=0$. Thus the remainders are at least $5/27$ times the expectations of $(X-s)^2(\delta-X)$ and $(X-t)^2X$, respectively.

Theorem~\ref{free} compares each observed loss to $G(X)$, and its optimal bodies and triangles realize the lower extremizing law. At either excluded endpoint of the mean interval the law must be a point mass.
\end{proof}

The role of the two principal representations of a moment vector is classical. See, for example, \cite[Lemma 2.1]{DS} for a general formulation. Here the systems are $1,x,x^2$ and their extension by $-f$. The positive third derivative of $-f$ in the open interval gives the required determinant sign by divided differences and Rolle's theorem. The geometric input is the shape of the optimal curve and the admissible reciprocal-cubic correction. The direct proof above also identifies the slack in the moment bounds.
\section{Comparison and checks}
The radius bound in the proof of Theorem~\ref{free} is a planar instance of the support estimates in \cite[Theorem 4]{K}. The universal lower bound $3\sqrt3/(4\pi)$ for the inscribed fraction is due to Sas \cite[p.~468]{Sas}. Our question concerns its upper bound subject to fixed isotropic radius. At $q=\sqrt2$ the two bounds agree. The estimates in \cite[Theorems 1.1 and 1.2]{FPS} use restrictions on extreme points or the position of an enclosing ellipsoid. Here new extreme points inside the disk are allowed in the moment problem, and the maximization keeps track of area.

The affine inequality \eqref{affine} and the technique of varying vertices belong to the study of isotropic constants. For a result on polytopal local maxima with a simplicial vertex see \cite[Theorem 1.2]{Kipp}. Related questions about inertia, perimeter and convexity in a two-axis symmetry class are treated in \cite[Theorem 2.9]{HGL}. The active disk constraint here leads to the count of critical points on the obstacle and to the terminal terms of \eqref{form}. We make no priority claim for these techniques.

For any prescribed area strictly between zero and the area of the unit disk, Bogosel \cite[Theorem 6 and its proof]{Bogo} gives an inscribed polygon of maximum perimeter among convex subsets of the disk. Here the objective is a polar moment and two complex moments are fixed. For intermediate areas our extremizers have exposed circular arcs. Polygonal free parts in convex shape optimization have a substantial history. In particular Lamboley and Novruzi \cite[Theorem 2.1]{LN} use strict concavity in the derivative variable, and Lamboley, Novruzi and Pierre \cite[Theorems 2.9 and 2.12]{LNP} use an estimate on the second derivative with a strictly negative leading Sobolev seminorm term, including a case with finite-dimensional constraints. The polar integral in our problem depends on the value of the polar support and has no such derivative term. Our argument uses positivity for the multiplier on the entire family of admissible directions constructed above.

Separate rational tests compare matrices assembled from the individual edge and endpoint terms with matrices from \eqref{form}. They also test the single-chord algebra and the second term of the expansion. One Lean development treats the positive direction of \eqref{single} under the cleared bound \eqref{chain}, the local polynomial identities and the path of positive squares with a fixed end or a positive endpoint penalty. These checks cover parts of the argument only. A second Lean file gives an algebraic version of the opposing-slope argument for arbitrary index sets. After scaling all losses and angular displacements by $1/\sqrt3$, it gives a common comparison parameter under exact pairwise budgets and produces two sharp witnesses. The derivation of these budgets from the geometry and the limiting arguments are outside the formal statements. A separate numerical and rational script checks the coefficients and tests the asymptotic profiles.

The last two sections on the optimal loss use the same extremizers. The weighted comparison uses the integer coefficient check described above. A third Lean draft targets a one-dimensional monotonicity criterion for the quadratic bounds. A fourth targets the two-moment comparison for arbitrary finite laws from the derivative assumptions, including its equality cases and the corrected geometric lower estimate. These two drafts failed to compile. The third derivative input \eqref{g3} and its link to the planar maximization are outside the formalization. The exact rational examples use a model function with the required derivative sign to check both directions and include distributions with zero masses.
\section*{Context and scope}
The setting of \cite[Theorem 2.9]{HGL} involves two axes of symmetry. Bogosel \cite{Bogo} studies perimeter under a disk constraint. In the notation of Herburt and Sakata \cite[Proposition 1.3]{HS}, the polar second moment corresponds to parameter four. Their local comparison concerns inscribed polygons containing the centre, with a prescribed number of vertices. Here we fix area and two complex moments, without prescribing symmetry or contacts. Luo, Shi and Xie \cite[Theorem 1, equation (1.5)]{LSX} give a lower bound for the polar moment about the centroid in terms of area and perimeter, with equality for equilateral triangles. We seek an upper bound under the disk and moment constraints. The moment space background in \cite[Lemma 2.1]{DS} concerns the distributional results at the end. These distinguish the optimal loss curve from the actual loss of a body.
\section*{Coverage and review}
The geometric maximization begins at the area of the inscribed equilateral triangle. The radius in the application is measured from the centroid. Two Lean files check local estimates and reductions. Two failed to compile. The geometry, limiting arguments and full derivative estimate rely on the written proofs. The Lean files, computations and logs remain private.

\section*{Human and AI contributions}
Xiao Yichen set the research direction and objectives, organized the work, allocated computing resources, made interim research decisions, selected the result and managed dissemination.

OpenAI Codex contributed to the mathematical exploration and proof derivations, Lean formalization, implementation, computational checks, literature searches and preparation of the manuscript.


\begin{thebibliography}{99}
\bibitem{Sas} Ernst Sas. \emph{Über eine Extremumeigenschaft der Ellipsen}. Compositio Mathematica 6, 468--470, 1939. \url{https://www.numdam.org/item/CM_1939__6__468_0/}
\bibitem{K} Scott Duke Kominers. \emph{Breaking the Fourth Wall: The Planar Centroid Banach--Mazur Diameter Is Strictly Less than 4}. arXiv 2610.13952v1, 2026. \url{https://arxiv.org/abs/2610.13952v1}
\bibitem{HGL} Antoine Henrot, Raphaël Gastaldello and Ilaria Lucardesi. \emph{About the Blaschke-Santaló diagram of area, perimeter and moment of inertia}. Preprint of 21 July, 2023. \url{https://cvgmt.sns.it/media/doc/paper/6157/Diagram-APW-submission.pdf}
\bibitem{Kipp} Christian Kipp. \emph{Isotropic constants and regular polytopes}. arXiv 2407.01353v2, 2025. \url{https://arxiv.org/abs/2407.01353v2}
\bibitem{FPS} Matthieu Fradelizi, Grigoris Paouris and Carsten Schütt. \emph{Simplices in the Euclidean Ball}. Canadian Mathematical Bulletin 55, 498--508, 2012. \url{https://doi.org/10.4153/CMB-2011-142-1}
\bibitem{Bogo} Beniamin Bogosel. \emph{A reverse isoperimetric inequality for convex shapes with inclusion constraint}. arXiv 2402.05648v1, 2024. \url{https://arxiv.org/abs/2402.05648v1}
\bibitem{LN} Jimmy Lamboley and Arian Novruzi. \emph{Polygons as optimal shapes with convexity constraint}. arXiv 0902.3062v1, 2009. \url{https://arxiv.org/abs/0902.3062v1}
\bibitem{LNP} Jimmy Lamboley, Arian Novruzi and Michel Pierre. \emph{Regularity and singularities of optimal convex shapes in the plane}. arXiv 1112.3054v1 (PDF title page), 2011. \url{https://arxiv.org/pdf/1112.3054v1}
\bibitem{DS} Holger Dette and Kirsten Schorning. \emph{Complete classes of designs for nonlinear regression models and principal representations of moment spaces}. Annals of Statistics 41, 1260--1267, 2013. \url{https://doi.org/10.1214/13-AOS1108}
\bibitem{HS} Irmina Herburt and Shigehiro Sakata. \emph{An extremum problem for the power moment of a convex polygon contained in a disc}. Advances in Geometry 21(4), 599--609, 2021. \url{https://doi.org/10.1515/advgeom-2021-0021}
\bibitem{LSX} Senping Luo, Boyi Shi and Bingbing Xie. \emph{The equilateral triangle, interaction energy, and a conjecture of Pólya}. arXiv 2612.35033v1, 2026. \url{https://arxiv.org/abs/2612.35033v1}
\end{thebibliography}
\end{document}